\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The biharmonic index of trees: another proof of a conjecture of Siami and Motee}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}

\newcommand{\BH}{\mathrm{BH}}
\newcommand{\file}[1]{\texttt{#1}}

\title[The biharmonic index of trees]{The biharmonic index of trees: another proof of a conjecture of Siami and Motee}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $0=\lambda_1<\lambda_2\le\dots\le\lambda_n$ be the Laplacian eigenvalues of a connected graph $G$ with $n$
vertices. The sum of the numbers $1/\lambda_i^2$ over $i\ge2$ measures how strongly noise disturbs a second-order
consensus network on $G$, and $n$ times this sum is the biharmonic index $\mathrm{BH}(G)$. Siami and Motee
conjectured in 2014 that among all trees with $n$ vertices the sum is smallest for the star and largest for the
path, and that the path has the largest sum even among all connected graphs. Lin stated the conjecture for trees
again in 2021, with uniqueness, and Kang proved it in November 2026. We give another proof for trees, which was found
independently of Kang's and has the same main steps, and we derive the statement for all connected graphs from it by a
known argument. Every tree $T$ with $n\ge3$ vertices satisfies
$n(n-2)+1/n\le\mathrm{BH}(T)\le n(n^2-1)(2n^2+7)/180$, with equality on the left only for the star and on the right
only for the path. The upper bound holds for all connected graphs, again with equality only for the path. The proof
is elementary. It writes $n\,\mathrm{BH}(T)$ as a sum of squares of whole numbers, one for every ordered pair of
edges, and shows that this sum grows when two pendant paths at a vertex are joined to one longer path. The lower
bound also follows from a theorem of Cheng on optimal designs, even for the sum of $1/\lambda_i^p$ with any $p>0$.
\end{abstract}

\maketitle

\section{Introduction}

Let $G$ be a connected graph with $n$ vertices, and let $0=\lambda_1<\lambda_2\le\dots\le\lambda_n$ be the
eigenvalues of its Laplacian matrix $L=D-A$, where $D$ is the diagonal matrix of the degrees and $A$ is the
adjacency matrix. The number
\begin{equation}\label{eq:BH}
  \BH(G)=n\sum_{i=2}^n\frac1{\lambda_i^2}
\end{equation}
is called the \emph{biharmonic index} of $G$. It is the sum of the squares of the biharmonic distances between all
unordered pairs of vertices \cite{WLY,YYZP}. We write $K_{1,n-1}$ for the star and $P_n$ for the path with $n$
vertices.

The question which trees have the smallest and the largest value comes from the theory of networks with noise.
Siami and Motee \cite{SM} study, among others, networks in which every vertex $i$ has a position $x_i$ and a
velocity $v_i$ with
\[
  \dot x=v,\qquad\dot v=-Lx-\beta Lv+\xi,
\]
where $\beta>0$ is a constant and $\xi$ is white noise whose covariance matrix is the identity. The expected value of
$\sum_i(x_i-\bar x)^2$, where $\bar x$ is the mean of the $x_i$, tends to a limit, which measures how strongly the noise
disturbs the network. By \cite[(18)]{SM} this limit is
\begin{equation}\label{eq:rho}
  \rho(G)=\frac1{2\beta}\sum_{i=2}^n\frac1{\lambda_i^2}=\frac{\BH(G)}{2\beta n}.
\end{equation}
Theorem 7 of \cite{SM} gives bounds for $\rho$ for all connected graphs, displayed there as (23), and Theorem 8 gives
bounds for trees with $n\ge5$ vertices, displayed as (25). The authors remark that the upper bound in (23) and both
bounds in (25) are not tight. They also state $\rho(P_n)$, which is (24), and $\rho(K_{1,n-1})$, which is (26), and
write after Theorem 8:
\begin{quote}
we conjecture that (24) and (26) provide tight upper and lower bounds for (25)
\end{quote}
The same sentence adds the conjecture that (24) is a tight upper bound for (23) as well. All these numbers are those of
version 2 of the preprint. The journal version was not accessible to us.

The question for trees came up again, apparently independently, in the language of \eqref{eq:BH}. Wei, Li and Yang
\cite[Problem 6.3]{WLY} asked for lower and upper bounds for the biharmonic index of trees with a given number of
vertices and for the extremal trees, and Lin \cite[Conjecture 5.3]{Lin} gave the problem the form of part (a) below, with
the addition that equality holds on the left only for the star and on the right only for the path.

\begin{conjecture}[Siami and Motee \cite{SM}, 2014; part (a) also Lin \cite{Lin}, 2021]\label{conj}\leavevmode
\begin{enumerate}
\item[(a)] Every tree $T$ with $n\ge5$ vertices satisfies $\BH(K_{1,n-1})\le\BH(T)\le\BH(P_n)$.
\item[(b)] Every connected graph $G$ with $n$ vertices satisfies $\BH(G)\le\BH(P_n)$.
\end{enumerate}
\end{conjecture}

For $n\ge5$ part (b) follows from the right inequality in (a), because the index becomes smaller when an edge is added to a
connected graph \cite[Theorem 16]{SM}, \cite[Theorem 4.5]{WLY}. Lin proved the left inequality in (a) for all trees with
$n\ge8$ vertices and diameter at least $\pi\sqrt[4]{7n/8}-1$ \cite[Theorem 5.2]{Lin}, and found the smallest and the
largest value for the trees of diameter $3$ and for a family of trees of diameter $4$
\cite[Theorems 5.1 and 5.5]{Lin}. The left inequality in (a) is also a consequence of a theorem of Cheng \cite{Cheng} from the
theory of optimal experimental designs,
because all trees with $n$ vertices have the same sum and the same product of the nonzero Laplacian eigenvalues.
Section~\ref{sec:powers} explains this and gives a short proof, also for the sum of the numbers $1/\lambda_i^p$ with a
real number $p>0$.

For networks of first order, $\dot x=-Lx+\xi$, the sum of the numbers $1/\lambda_i$ takes the place of the sum in
\eqref{eq:rho}. For a tree, $n$ times this sum is the sum of the distances between all pairs of vertices, and it is a
classical result that the star and the path are the extremal trees here, too, see \cite[Theorem 2.3]{EJS} and
\cite[Theorem 4]{SM}.

\subsection*{An earlier proof}

Part (a) of Conjecture~\ref{conj} was first proved by Kang \cite[Theorem 1.1]{Kang}, with both cases of equality and for all
$n\ge5$. The preprint was posted on MathDB on 17 November 2026, and it also reports a formal proof in Lean. As we have just
seen, part (b) follows from this theorem and the known fact about additional edges. The first version of the present paper was made public on
25 December 2026, without knowledge of Kang's work, and called both parts open. That was wrong.

The two proofs were found independently, but they have the same main steps: the entries of the inverse of the edge version
of the Laplacian matrix (Lemma~\ref{lem:formula}), the sum over pairs of edges, the lower bound that is read off from it, and for
the upper bound the step in which two pendant paths at a vertex are joined to one. The comparison starts in both proofs
with the path, where the step changes nothing. They differ in the proof that the sum
grows in this step. Kang computes the change as an explicit polynomial, and all its terms are positive. In
Section~\ref{sec:upper} we let the number of vertices grow by one and show that the difference of the two sums grows too, because it
changes by a sum of positive terms. Kang's preprint does not treat the connection with consensus networks, all connected graphs
(Corollary~\ref{cor:graphs}) and other powers of the eigenvalues (Proposition~\ref{prop:star}).

\subsection*{Results}

We give our proof of both parts of Conjecture~\ref{conj}, with uniqueness.

\begin{theorem}\label{thm:main}
Every tree $T$ with $n\ge3$ vertices satisfies
\[
  n(n-2)+\frac1n\ \le\ \BH(T)\ \le\ \frac{n(n^2-1)(2n^2+7)}{180}.
\]
Equality holds on the left only for the star and on the right only for the path.
\end{theorem}

\begin{corollary}\label{cor:graphs}
Every connected graph $G$ with $n\ge3$ vertices satisfies $\BH(G)\le n(n^2-1)(2n^2+7)/180$, with equality only for
the path.
\end{corollary}

By \eqref{eq:rho} this means that $\rho(T)$ lies between $\frac1{2\beta}\bigl(n-2+\frac1{n^2}\bigr)$ and
$\frac1{360\beta}(n^2-1)(2n^2+7)$ for every tree $T$. These two numbers are (26) and (24) in \cite{SM}, written in another
way. The values of $\BH$ for the star and the path were also computed in \cite[Section VI]{YYZP}.

The proof is elementary. In Section~\ref{sec:formula} we write $n\BH(T)$ as a sum of squares of whole numbers, one for
every ordered pair of edges of $T$. The lower bound follows at once. For the upper bound we join two pendant paths at a
vertex of $T$ to one longer path and show that the sum grows. After finitely many such steps the tree is a path.

\section{A sum over pairs of edges}\label{sec:formula}

Let $T$ be a tree with $n\ge2$ vertices. For edges $e$ and $f$ of $T$ let $N(e,f)$ be the number of unordered pairs of
vertices for which the path between them contains both $e$ and $f$. Here $e=f$ is allowed. If $T-e$ has
components with $a$ and $n-a$ vertices, then $N(e,e)=a(n-a)$. If $e\ne f$, then $T-e-f$ has three components. One of
them contains an end of $e$ and no end of $f$, one contains an end of $f$ and no end of $e$, and the third one lies
between $e$ and $f$. We call the first two the outer components. If they have $a$ and $b$ vertices, then $N(e,f)=ab$,
because the path between two vertices contains $e$ and $f$ exactly if one of the vertices lies in each outer component. Let
\[
  S(T)=\sum_{e,f}N(e,f)^2,
\]
where the sum runs over all ordered pairs of edges, including the pairs with $e=f$.

\begin{lemma}\label{lem:formula}
$n\BH(T)=S(T)$.
\end{lemma}

The proof computes the inverse of the matrix $K$ below. Its entries are known: Merris \cite{Merris} described them, and
\cite[Theorem 2.12]{HM} has them, up to their signs, in the form that we need. We include the short computation.

\begin{proof}
Choose a direction for every edge, and let $B$ be the matrix with a row for every vertex and a column for every edge in
which the column of $e$ has the entry $1$ at the head of $e$, the entry $-1$ at its tail, and $0$ elsewhere. Then
$L=BB^{\mathsf T}$. The matrix $K=B^{\mathsf T}B$ of order $n-1$ has the eigenvalues $\lambda_2,\dots,\lambda_n$, because
$BB^{\mathsf T}$ and $B^{\mathsf T}B$ have the same nonzero eigenvalues with the same multiplicities, and $L$ has $n-1$ of
them. So $K$ is invertible, and $\sum_{i\ge2}1/\lambda_i^2$ is the trace of $K^{-2}$. Since $K^{-1}$ is symmetric, this is the
sum of the squares of all entries of $K^{-1}$.

For an edge $e$ let $X_e$ be the set of vertices of the component of $T-e$ that contains the head of $e$, and let $y_e$ be
the vector with the entries $1-|X_e|/n$ at the vertices in $X_e$ and $-|X_e|/n$ at all others. The entry of
$B^{\mathsf T}y_e$ at an edge $f$ is the value of $y_e$ at the head of $f$ minus the value at the tail of $f$. It is $1$ for
$f=e$. For $f\ne e$ it is $0$, because both ends of $f$ lie in the same component of $T-e$. So the matrix $Y$ with the
columns $y_e$ satisfies $B^{\mathsf T}Y=I$. The columns of $Y$ have sum $0$. The columns of $B$ also have sum $0$, and they
span a space of dimension $n-1$, so they span all vectors with sum $0$. Hence $Y=BM$ for some matrix $M$. Now
$I=B^{\mathsf T}BM=KM$ shows $M=K^{-1}$, and $Y^{\mathsf T}Y=M^{\mathsf T}KM=K^{-1}$. Therefore the entry of $K^{-1}$ at $(e,f)$
is
\[
  \sum_vy_e(v)\,y_f(v)=|X_e\cap X_f|-\frac{|X_e|\,|X_f|}n .
\]
If we reverse the direction of $e$, then $y_e$ is replaced by $-y_e$, and the square of the entry stays the same. For $e=f$ the
entry is $a-a^2/n=N(e,e)/n$ with $a=|X_e|$. For $e\ne f$ we choose the directions such that $X_e$ and $X_f$ are the two
outer components of $T-e-f$. They are disjoint, and the entry is $-N(e,f)/n$. So the sum of the squares of all entries is
$S(T)/n^2$, and $\BH(T)=S(T)/n$.
\end{proof}

\section{The lower bound}\label{sec:lower}

Let $T$ be a tree with $n\ge3$ vertices. For every edge $N(e,e)=a(n-a)\ge n-1$, with equality only if $a=1$ or $a=n-1$, that
is if one end of $e$ is a leaf. For $e\ne f$ we have $N(e,f)\ge1$. There are $n-1$ edges, so
\[
  S(T)\ge(n-1)(n-1)^2+(n-1)(n-2)=(n-1)(n^2-n-1).
\]
Equality forces that every edge has an end that is a leaf, and since $n\ge3$ this means that $T$ is a star. For the star
all the numbers $N(e,f)$ with $e\ne f$ are $1$, so equality holds. By Lemma~\ref{lem:formula} the lower bound for $\BH(T)$
is $(n-1)(n^2-n-1)/n=n(n-2)+1/n$. This proves the left half of Theorem~\ref{thm:main}.

\section{The upper bound}\label{sec:upper}

Let $T$ be a tree with $n$ vertices that is not a path. We take a leaf of $T$ as the root and choose a vertex $u$ of degree at
least $3$ whose distance from the root is as large as possible. At least two components of $T-u$ do not contain the root. By
the choice of $u$ they contain no vertex that has degree at least $3$ in $T$. So they are paths, and each of them is joined
to $u$ by an edge at one of its ends. Hence there are two pendant paths $u,p_1,\dots,p_a$ and $u,q_1,\dots,q_b$ with
$a,b\ge1$, where $p_a$ and $q_b$ are leaves. Let $T'$ be the tree that arises from $T$ if we delete the edge $uq_1$ and
add the edge $p_aq_1$, see Figure~\ref{fig:step}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.85,v/.style={circle,fill,inner sep=1.4pt}]
  \draw (0,0) ellipse [x radius=1.1,y radius=0.7];
  \node at (-0.35,0) {$R$};
  \node[v,label=left:{$u$}] (u) at (1.1,0) {};
  \node[v,label=above:{$p_1$}] (p1) at (2,0.5) {};
  \node[v,label=above:{$p_a$}] (pa) at (3.6,0.5) {};
  \node[v,label=below:{$q_1$}] (q1) at (2,-0.5) {};
  \node[v,label=below:{$q_b$}] (qb) at (3.6,-0.5) {};
  \draw (u)--(p1);
  \draw (u)--(q1);
  \draw[dashed] (p1)--(pa);
  \draw[dashed] (q1)--(qb);
  \node at (-1.7,0) {$T$};
  \begin{scope}[xshift=6.3cm]
  \draw (0,0) ellipse [x radius=1.1,y radius=0.7];
  \node at (-0.35,0) {$R$};
  \node[v,label=left:{$u$}] (u) at (1.1,0) {};
  \node[v,label=above:{$p_1$}] (p1) at (2,0) {};
  \node[v,label=above:{$p_a$}] (pa) at (3.4,0) {};
  \node[v,label=above:{$q_1$}] (q1) at (4.3,0) {};
  \node[v,label=above:{$q_b$}] (qb) at (5.7,0) {};
  \draw (u)--(p1);
  \draw[dashed] (p1)--(pa);
  \draw (pa)--(q1);
  \draw[dashed] (q1)--(qb);
  \node at (-1.7,0) {$T'$};
  \end{scope}
\end{tikzpicture}
\caption{Two pendant paths at $u$ are joined to one.}\label{fig:step}
\end{figure}

\begin{lemma}\label{lem:step}
$S(T)<S(T')$.
\end{lemma}

This lemma proves the upper bound. In $T'$ the vertex $p_a$ is no longer a leaf, the degree of $u$ is still at least $2$, and
the other degrees are the same as in $T$. So $T'$ has one leaf less than $T$. As long as the tree is not a path we can repeat
the step, and after finitely many steps we arrive at $P_n$. Hence $S(T)<S(P_n)$ for every tree $T$ with $n$ vertices that is
not a path. The value of $S(P_n)$ is computed at the end of this section.

\begin{proof}[Proof of Lemma~\ref{lem:step}]
Let $R$ be the tree that remains if all vertices $p_i$ and $q_j$ are deleted from $T$. It is the same for $T'$. Since $u$ has
degree at least $3$ in $T$, the tree $R$ has at least one edge, and $n\ge a+b+2$. For an edge $e$ of $T$ or $T'$ let $s_e$ be
the number of vertices on the side of $e$ that does not contain $u$. For the edges outside $R$ these are the numbers
$1,\dots,a$ and $1,\dots,b$ in $T$, and $1,\dots,a+b$ in $T'$. Let $\sigma(l)=1^2+2^2+\dots+l^2$. We split $S(T)$ and
$S(T')$ into three parts.

\emph{Both edges in $R$.} In both trees the $a+b$ vertices outside $R$ hang at $u$. So $N(e,f)$ is the same in $T$ and in
$T'$.

\emph{One edge $e$ outside $R$ and one edge $f$ in $R$.} Here $N(e,f)=s_es_f$. The number $s_f$ is the same in both trees.
Since every such pair occurs in two orders, this part of the sum is
\[
  2\Bigl(\sum_{e\notin R}s_e^2\Bigr)\Bigl(\sum_{f\in R}s_f^2\Bigr).
\]
The second factor is positive and the same in both trees. The first factor is $\sigma(a)+\sigma(b)$ in $T$ and
$\sigma(a+b)=\sigma(a)+\sum_{j=1}^b(a+j)^2$ in $T'$, which is larger. So this part is larger in $T'$.

\emph{Both edges outside $R$.} If $e$ and $f$ lie on the same pendant path and $s_e\le s_f$, then $N(e,f)=s_e(n-s_f)$. This
includes $e=f$. If they lie on different pendant paths, which happens only in $T$, then $N(e,f)=s_es_f$. So the pairs on one
pendant path $u,x_1,\dots,x_l$ contribute
\begin{equation}\label{eq:F}
  F_n(l)=\sum_{j=1}^l(n-j)^2\bigl(j^2+2\sigma(j-1)\bigr)=\sum_{j=1}^l(n-j)^2c_j
  \qquad\text{with}\qquad c_j=\frac{j(2j^2+1)}3 ,
\end{equation}
and this part of the sum is $F_n(a)+F_n(b)+2\sigma(a)\sigma(b)$ in $T$ and $F_n(a+b)$ in $T'$. We fix $a$ and $b$ and
consider the difference
\[
  \Delta(n)=F_n(a+b)-F_n(a)-F_n(b)-2\sigma(a)\sigma(b)
\]
as a function of the integer $n\ge a+b+1$. We show that $\Delta(a+b+1)=0$ and that $\Delta(n+1)>\Delta(n)$ for all
$n\ge a+b+1$. Then $\Delta(n)>0$ for the number $n$ of vertices of $T$, because it is at least $a+b+2$, and the lemma is proved.

Let $m=a+b+1$. The formulas for the numbers $N(e,f)$ of edges outside $R$ also hold if $R$ consists of $u$ alone. We
apply them to the path $P_m$ in two ways. If $u$ is one of its ends, then all edges lie on one pendant path, and
$S(P_m)=F_m(a+b)$. If $u$ is the vertex with $a$ vertices on one side and $b$ vertices on the other side, then
$S(P_m)=F_m(a)+F_m(b)+2\sigma(a)\sigma(b)$. Hence $\Delta(m)=0$.

Now we compare $\Delta(n+1)$ and $\Delta(n)$. Since $\Delta$ is symmetric in $a$ and $b$, we may assume $b\le a$. Put
$w_j(n)=\bigl((n+1-j)^2-(n-j)^2\bigr)c_j=(2(n-j)+1)c_j$. Then
\[
  \Delta(n+1)-\Delta(n)=\sum_{j=a+1}^{a+b}w_j(n)-\sum_{j=1}^bw_j(n)=\sum_{j=1}^b\bigl(w_{a+j}(n)-w_j(n)\bigr).
\]
The right side is a linear function of $n$ with the slope $2\sum_{j=1}^b(c_{a+j}-c_j)$, which is positive, because $c_j$ grows with $j$.
So it is enough to show that it is positive for $n=m$. When $j$ runs from $1$ to $b$, then $m-j$ runs through the numbers
$a+b,\dots,a+1$. Thus
\begin{align*}
  \Delta(m+1)-\Delta(m)&=\sum_{j=1}^b\bigl(w_{m-j}(m)-w_j(m)\bigr)
    =\sum_{j=1}^b\bigl((2j+1)\,c_{m-j}-(2(m-j)+1)\,c_j\bigr)\\
  &=\sum_{j=1}^b(2j+1)(2(m-j)+1)\bigl(g(m-j)-g(j)\bigr),
\end{align*}
where
\[
  g(x)=\frac{c_x}{2x+1}=\frac{x}{2x+1}\cdot\frac{2x^2+1}3 .
\]
Both factors of $g(x)$ grow with $x>0$, so $g$ does. For $1\le j\le b$ we have $m-j\ge a+1>b\ge j$. So all terms of the sum
are positive.
\end{proof}

It remains to compute $S(P_n)$. With one end of the path as $u$ we get from \eqref{eq:F}
\[
  S(P_n)=F_n(n-1)=\frac23\sum_{j=1}^{n-1}(n-j)^2j^3+\frac13\sum_{j=1}^{n-1}(n-j)^2j .
\]
The formulas for the sums of the numbers $j^k$ with $k\le5$ show that the first sum is $n^2(n^2-1)(n^2+1)/60$ and the second
one is $n^2(n^2-1)/12$. So $S(P_n)=n^2(n^2-1)(2n^2+7)/180$. Division by $n$ gives the upper bound for $\BH(T)$, and the proof
of Theorem~\ref{thm:main} is complete.

\section{All connected graphs}\label{sec:graphs}

As mentioned in the introduction, it is known that additional edges make the index smaller. We repeat the argument.

\begin{proof}[Proof of Corollary~\ref{cor:graphs}]
Let $T$ be a spanning tree of $G$. The matrix $L(G)$ is the sum of $L(T)$ and of one positive semidefinite matrix for every
edge of $G$ that is not in $T$. So the $i$th smallest eigenvalue of $L(G)$ is at least the $i$th smallest eigenvalue of $L(T)$,
for every $i$. If $G\ne T$, then the trace of $L(G)$ is larger than the trace of $L(T)$, and at least one eigenvalue is
larger. It is not the first one, which is $0$ for both graphs. Hence $\BH(G)\le\BH(T)$ with equality only for $G=T$, and
Theorem~\ref{thm:main} gives the rest.
\end{proof}

\section{Other powers of the eigenvalues}\label{sec:powers}

For a real number $p>0$ let $Z_p(G)=\sum_{i=2}^n\lambda_i^{-p}$. So $\BH(G)=nZ_2(G)$, and $nZ_1(T)$ is the sum of the
distances between all pairs of vertices of a tree $T$. For the star, $n-2$ of the numbers $\lambda_2,\dots,\lambda_n$ are $1$
and one is $n$.

\begin{proposition}\label{prop:star}
Let $p>0$ be a real number. Every tree $T$ with $n\ge3$ vertices satisfies $Z_p(T)\ge n-2+n^{-p}$, with equality only for
the star.
\end{proposition}

This follows from a theorem of Cheng \cite[Theorem 2.1]{Cheng}. For two functions $f$ and $g$ with certain properties the
theorem finds the minimum of $\sum f(x_i)$ over all positive numbers $x_1,\dots,x_m$ for which $\sum x_i$ and $\sum g(x_i)$
are given. With $f(x)=x^{-p}$ and $g(x)=-\log x$, that is for a given sum and a given product, it says that the minimum is
attained if all $x_i$ except the largest one are equal. For every tree with $n$ vertices the numbers
$\lambda_2,\dots,\lambda_n$ have the sum $2(n-1)$ and the product $n$, and for the star all of them except the largest one are
equal. Cheng proved the theorem for the comparison of experimental designs. The connected designs with blocks of size two and
the smallest possible number of blocks are trees, and it is known that the star is the best of them for $p=1$ and also if one
wants the largest $\lambda_2$ \cite[Section 9.1]{BC}. We have not seen Proposition~\ref{prop:star} in the literature, and we
give a short direct proof.

\begin{proof}
The sum of the numbers $\lambda_2,\dots,\lambda_n$ is the trace of $L$, which is $2(n-1)$. Their product is $n$, because by the
matrix-tree theorem it is $n$ times the number of spanning trees of $T$. None of them is larger than $n$: if $L'$ is the
Laplacian matrix of the complement of $T$, then $L+L'=nI-J$, where all entries of $J$ are $1$. So an eigenvector of $L$ for the
eigenvalue $\lambda_i$ with $i\ge2$, which has sum $0$, is an eigenvector of $L'$ for the eigenvalue $n-\lambda_i$, and this is
not negative.

Since $n-1>\log n$, there is a real number $\alpha$ with $\alpha(n-1-\log n)=n^{-p}-1+p\log n$. For $x>0$ let
\[
  h(x)=x^{-p}-1-\alpha(x-1)+(p+\alpha)\log x .
\]
Then $h(1)=0$, $h'(1)=0$ and, by the choice of $\alpha$, also $h(n)=0$. The function $xh'(x)=-px^{-p}-\alpha x+p+\alpha$ is
strictly concave, so it has at most two zeros. One of them is $1$. Since $h(1)=h(n)=0$, there is another one, $z$, with
$1<z<n$. So $h'(x)$ is positive for $1<x<z$ and negative for $x<1$ and for $x>z$. It follows that $h(x)\ge0$ for $0<x\le n$,
with equality only for $x=1$ and $x=n$. We add the inequalities $h(\lambda_i)\ge0$ for $i=2,\dots,n$ and use the sum and the
product of the $\lambda_i$:
\[
  Z_p(T)\ge(n-1)+\alpha(n-1)-(p+\alpha)\log n=n-2+n^{-p}.
\]
If equality holds, then every $\lambda_i$ with $i\ge2$ is $1$ or $n$, and since their product is $n$, one of them is $n$. Then
$0$ is at least a double eigenvalue of $L'$, so the complement of $T$ is not connected. This means that there is a number $r$
with $1\le r\le n-1$ such that $T$ contains all $r(n-r)$ edges between some $r$ vertices and the other $n-r$ vertices. As $T$ has
only $n-1$ edges, $r$ is $1$ or $n-1$, and $T$ is a star. For the star equality holds.
\end{proof}

For $p=2$ this is again the left half of Theorem~\ref{thm:main}. We do not know whether the path has the largest value of $Z_p$
among all trees with $n$ vertices for every real number $p\ge1$. This is classical for $p=1$, and Theorem~\ref{thm:main} is the
case $p=2$. By a standard fact on majorization it would be true for all $p\ge1$ if the following question had a positive answer.
Is the sum of the $k$ largest of the numbers $1/\lambda_2,\dots,1/\lambda_n$ of a tree with $n$ vertices largest for the path, for
every $k$ with $1\le k\le n-1$? For $k=1$ the answer is yes, because Fiedler \cite[4.3]{Fiedler} proved that
$\lambda_2\ge2(1-\cos(\pi/n))$ for every connected graph, and for $k=n-1$ this is the case $p=1$ again.

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files. They are written in Python, need no other packages and share no code.
Together they run for less than a minute. No computation is used in the proofs.

The program \file{verify.py} computes $\BH$ from the definition \eqref{eq:BH}, by way of the characteristic polynomial of
$L$, in exact arithmetic. It checks Theorem~\ref{thm:main} for all $985$ trees with $3$ to $12$ vertices, up to isomorphism, and
Lemma~\ref{lem:step} for every pair of pendant paths at a vertex of one of these trees. It checks
Corollary~\ref{cor:graphs} for all connected graphs with $3$ to $6$ vertices. For the same $985$ trees it also finds that $Z_p$ is
smallest only for the star and largest only for the path for $p=1,2,\dots,8$, and, in floating point arithmetic, that the
answer to the question at the end of Section~\ref{sec:powers} is yes.

The program \file{second\_check.py} follows the proof. For all trees with $3$ to $8$ vertices it checks
Lemma~\ref{lem:formula}, with the pseudoinverse of $L$, Theorem~\ref{thm:main}, and the values of the three parts of $S(T)$
and $S(T')$ in the proof of Lemma~\ref{lem:step}. It also tests the two properties of $\Delta$ for $a+b\le30$, the formula
for $S(P_n)$ for $n\le300$, and, in floating point arithmetic, the properties of the function $h$ in Section~\ref{sec:powers}.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}